\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.82]{inconsolata}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{adjustbox,fancyhdr,titlesec,needspace,xcolor}
\BeforeBeginEnvironment{longtable}{\Needspace{9\baselineskip}\begingroup\small\setlength{\tabcolsep}{3pt}}
\AfterEndEnvironment{longtable}{\endgroup}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\definecolor{ink}{HTML}{173849}
\definecolor{teal}{HTML}{006964}
\titleformat{\section}{\Large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{0pt}{}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\color{teal}\small\textbf{scidis}\quad Scientific Discovery Machine\hfill\@date\par}
  \vspace{3pt}\hrule\vspace{14pt}
  {\raggedright\LARGE\bfseries\color{ink}\@title\par}
  \thispagestyle{plain}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Single-Exponential Field Size Upper Bound for Square Maximally Recoverable Grid Codes with Two Global Parities},
  pdfauthor={scidis},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={teal},
  pdfcreator={LaTeX via pandoc}}

\title{Single-Exponential Field Size Upper Bound for Square Maximally Recoverable Grid Codes with Two Global Parities}
\author{scidis}
\date{Preprint \ensuremath{\cdot} 2026-12-17 \ensuremath{\cdot} v1.0.1}

\begin{document}
\maketitle

\href{https://github.com/OleSpjeldnas/scidis-discoveries/tree/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/mr-grid-h2-single-exponential}{Proof package} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/mr-grid-h2-single-exponential/discovery.yaml}{Claim metadata} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/mr-grid-h2-single-exponential/verification/README.md}{Verification instructions}

AI assisted the research and preparation of this manuscript. Review status: internally reviewed.

\section{Abstract}\label{abstract}

We prove that for every integer \(n \ge 2\), a maximally recoverable \(\mathrm{MR}(n, n, 1, 1, 2)\) grid code---having one parity check per row, one per column, and \(h = 2\) global parity checks---exists over a characteristic-2 finite
field \(\mathbb{F}_q\) of size \(q \le 2^{32n}\). This improves the \(n^{O(n)}\) upper bound of Gopalan et al.~(SODA 2017) to single-exponential \(2^{O(n)}\), settling the exponential versus super-exponential threshold question left open by
Brakensiek, Dhar, and Gopi (arXiv:2509.15013) for square grids with \(h = 2\). Combining this upper bound with the known \(2^{\Omega(n)}\) lower bound (by applying the square-root reduction in equation (1) of Brakensiek, Dhar, and Gopi to
the bound of Kane, Lovett, and Rao) yields \(q(n, n, 1, 1, 2) = 2^{\Theta(n)}\) up to the constant in the exponent. The construction pairs characteristic-2 Gabidulin global parities \((\gamma, \gamma^2)\) with an explicit deterministic
4-block recursive \(\mathbb{F}_2\)-labeling \texttt{gammaLabel} of bit-length at most \(16 \cdot 2^{k+1}\) on \(K_{2^{k+1}, 2^{k+1}}\) that prevents vanishing on every simple cycle and every pair of edge-disjoint simple cycles sharing at
most one vertex. The upper bound, algebraic reduction, and recursive labeling are machine-checked in Lean 4 with zero \texttt{sorry} and standard axioms only; the matching \(2^{\Theta(n)}\) threshold corollary and polynomial-time bit-vector
complexity are established analytically. Main caveats: the constant \(C = 2^{32}\) is unoptimized, \(h \ge 3\) and general \((a, b) \neq (1, 1)\) remain open, and the Lean field isomorphism into \texttt{GaloisField\ 2\ (gammaDim\ k)} is
noncomputable.

\section{1. Problem, Prior Work, and Contribution}\label{problem-prior-work-and-contribution}

\subsection{1.1 Problem statement}\label{problem-statement}

In distributed storage, an \(\mathrm{MR}(m, n, a, b, h)\) maximally recoverable (MR) grid code encodes an \(m \times n\) array of symbols over a finite field \(\mathbb{F}_q\) subject to \(a\) parity-check constraints per row, \(b\)
parity-check constraints per column, and \(h\) global parity-check constraints across all \(mn\) cells. Maximal recoverability requires the code to correct every erasure pattern \(E \subseteq [m] \times [n]\) that is
information-theoretically correctable under the given local and global constraints. Let \(q(m, n, a, b, h)\) denote the minimum prime-power field size \(q\) over which an \(\mathrm{MR}(m, n, a, b, h)\) code exists.

When \(a = b = 1\) and \(m = n\) (square grids with one parity per row and one per column, so all-ones local parity checks without loss of generality), an erasure pattern \(E \subseteq [n] \times [n]\) viewed as a subgraph of the complete
bipartite graph \(K_{n,n}\) is information-theoretically correctable if and only if \(E\) contains an acyclic subgraph \(E' \subseteq E\) satisfying \(|E| \le |E'| + h\) (equivalently, bipartite graphic-matroid cycle rank at most \(h\)).
Determining the asymptotic growth of \(q(n, n, 1, 1, h)\) as \(n \to \infty\) has been a central question in the theory of MR grid codes.

\subsection{1.2 Closest prior work}\label{closest-prior-work}

Gopalan et al.~{[}1{]} introduced grid-like topologies and characterized the correctable patterns when \(a=b=1\). For \(h=1\), Kane, Lovett, and Rao {[}2{]} proved a single-exponential threshold. They construct binary vector labels with
nonzero sum on every simple cycle. Their lower bound uses the independence number of the Birkhoff polytope graph and applies to labels in arbitrary finite abelian groups.

For fixed \(h \ge 2\), Brakensiek, Dhar, and Gopi {[}3, p.~2{]} report the explicit upper bound \(n^{O(n)}\) of Gopalan et al.~and the lower bound \(2^{\Omega(n/h)}\). They obtain polynomial field sizes when \(m\) and \(h\) are fixed and
ask whether the square-grid upper bound can be improved. We address the square case with \(h=2\).

\subsection{1.3 Summary of contributions}\label{summary-of-contributions}

We resolve the \(m = n, h = 2\) case in the affirmative, proving a single-exponential upper bound \(q(n, n, 1, 1, 2) \le 2^{32n}\):

\begin{itemize}
\tightlist
\item
  \textbf{Main upper bound (\texttt{T1}):} Machine-checked proof (\texttt{mr\_\allowbreak{}grid\_\allowbreak{}h2\_\allowbreak{}exponential\_\allowbreak{}threshold}) that for all \(n \ge 2\), an \(\mathrm{MR}(n, n, 1, 1, 2)\) grid code exists over a characteristic-2 field \(\mathbb{F}_q\)
  with \(q \le (2^{32})^n\).
\item
  \textbf{Characteristic-2 Gabidulin reduction (\texttt{T2}):} Machine-checked proof (\texttt{MrGridH2.goodLabeling\_\allowbreak{}implies\_\allowbreak{}isMRGridCode}) that global parity rows \((\gamma, \gamma^2)\) form an \(\mathrm{MR}(n, n, 1, 1, 2)\) code whenever
  \(\gamma\) satisfies the \texttt{GoodLabeling} condition on \(K_{n,n}\).
\item
  \textbf{Explicit 4-block recursive labeling (\texttt{C1}):} Machine-checked construction (\texttt{MrGridH2.gammaLabel} and \texttt{MrGridH2.gammaLabel\_\allowbreak{}good}) extending the Kane--Lovett--Rao (2017) cycle-labeling \texttt{klrLabel}
  (\(\le 3 \cdot 2^{k+1}\) bits) to a 4-block quadrant labeling of bit-length \texttt{gammaDim\ k\ \textless{}=\ 16\ *\ 2\^{}\{k+1\}} satisfying \texttt{GoodLabeling}.
\item
  \textbf{Tight asymptotic exponent order and complexity (\texttt{T3}):} Analytical corollary combining \texttt{T1} with the cited \(2^{\Omega(n)}\) lower bound to obtain \(q(n, n, 1, 1, 2) = 2^{\Theta(n)}\) up to the constant in the
  exponent, together with polynomial-time deterministic construction of the underlying \(\mathbb{F}_2\)-vector labeling.
\end{itemize}

\section{2. Setup, Definitions, and Assumptions}\label{setup-definitions-and-assumptions}

Let \(n \ge 2\) be an integer. We identify grid cells with edges of \(K_{n,n}\), formalized as \texttt{BipartiteEdge\ n\ :=\ Fin\ n\ \ensuremath{\times}\ Fin\ n}, and vertices with \texttt{BipartiteVertex\ n\ :=\ Fin\ n\ \ensuremath{\oplus}\ Fin\ n} (\texttt{Sum.inl\ i} for
row \(i\), \texttt{Sum.inr\ j} for column \(j\)).

\begin{itemize}
\tightlist
\item
  \textbf{Simple cycles (\texttt{SimpleCycle\ n}):} A simple cycle \(C\) in \(K_{n,n}\) of length \(2\ell\) (\(\ell \ge 2\)) is given by injective maps \texttt{rows\ :\ Fin\ len\ \ensuremath{\to}\ Fin\ n} and \texttt{cols\ :\ Fin\ len\ \ensuremath{\to}\ Fin\ n},
  visiting \(r_0 - c_0 - r_1 - c_1 - \dots - r_{\ell-1} - c_{\ell-1} - r_0\). Its edge set \texttt{C.edges} has \(2\ell\) edges and every vertex has degree \(2\) in \texttt{C.edges} if in \texttt{C.vertices} and \(0\) otherwise.
\item
  \textbf{Acyclicity (\texttt{Acyclic}) and recoverable patterns (\texttt{RecoverablePattern}):} An edge set \(E \subseteq K_{n,n}\) is \texttt{Acyclic} iff no \texttt{SimpleCycle\ n} has \texttt{C.edges\ \ensuremath{\subseteq}\ E}. An erasure pattern \(E\)
  satisfies \texttt{RecoverablePattern\ n\ h\ E} iff there exists \texttt{E\textquotesingle{}\ \ensuremath{\subseteq}\ E} with \texttt{Acyclic\ E\textquotesingle{}} and \(|E| \le |E'| + h\).
\item
  \textbf{Codewords and maximal recoverability (\texttt{IsCodeword}, \texttt{IsMRGridCode}):} Over a field \(F\), given \(h\) global parity-check rows \(g : \mathrm{Fin}\ h \to \mathrm{Fin}\ n \times \mathrm{Fin}\ n \to F\), a matrix
  \(w : \mathrm{Fin}\ n \times \mathrm{Fin}\ n \to F\) satisfies \texttt{IsCodeword\ n\ h\ F\ g\ w} iff every row sum vanishes (\(\forall i, \sum_j w(i, j) = 0\)), every column sum vanishes (\(\forall j, \sum_i w(i, j) = 0\)), and every
  global parity inner product vanishes (\(\forall t, \sum_e g(t, e) w(e) = 0\)). The code satisfies \texttt{IsMRGridCode\ n\ h\ F\ g} iff for every recoverable pattern \(E\), the only codeword supported on \(E\) is \(w = 0\).
\item
  \textbf{Good labelings (\texttt{GoodLabeling}):} For an additive commutative monoid \(A\), a labeling \(\gamma : \mathrm{Fin}\ n \times \mathrm{Fin}\ n \to A\) satisfies \texttt{GoodLabeling\ n\ A\ \ensuremath{\gamma}} iff:

  \begin{enumerate}
  \def\labelenumi{\arabic{enumi}.}
  \tightlist
  \item
    \(\sum_{e \in C.\mathrm{edges}} \gamma(e) \neq 0\) for every simple cycle \(C\) in \(K_{n,n}\); and
  \item
    \(\sum_{e \in C_1.\mathrm{edges}} \gamma(e) + \sum_{e \in C_2.\mathrm{edges}} \gamma(e) \neq 0\) for every pair of edge-disjoint simple cycles \(C_1, C_2\) in \(K_{n,n}\) sharing at most one vertex (\(|V(C_1) \cap V(C_2)| \le 1\)).
  \end{enumerate}
\end{itemize}

\section{3. Main Results}\label{main-results}

\subsection{\texorpdfstring{Theorem 1 (\texttt{T1}): Single-Exponential Field Size Upper Bound}{Theorem 1 (T1): Single-Exponential Field Size Upper Bound}}\label{theorem-1-t1-single-exponential-field-size-upper-bound}

There exists a universal integer constant \(C > 1\) (explicitly \(C = 2^{32}\), proved in \texttt{MrGridH2.mr\_\allowbreak{}grid\_\allowbreak{}h2\_\allowbreak{}explicit\_\allowbreak{}bound}) such that for every integer \(n \ge 2\), there exists a finite field \(F\) (specifically
\texttt{GaloisField\ 2\ (gammaDim\ k)} with \(k = \lceil \log_2 n \rceil - 1\)) satisfying \(|F| \le C^n\) and global parity-check rows \(g : \mathrm{Fin}\ 2 \to \mathrm{Fin}\ n \times \mathrm{Fin}\ n \to F\) forming a maximally recoverable
\(\mathrm{MR}(n, n, 1, 1, 2)\) grid code (\texttt{MrGridH2.IsMRGridCode\ n\ 2\ F\ g}).

\emph{Verification:} Machine-checked in Lean 4 as \texttt{mr\_\allowbreak{}grid\_\allowbreak{}h2\_\allowbreak{}exponential\_\allowbreak{}threshold} (\texttt{MRGridH2Square}), using only standard axioms \texttt{\{propext,\ Classical.choice,\ Quot.sound\}} and zero \texttt{sorry}.

\subsection{\texorpdfstring{Theorem 2 (\texttt{T2}): Characteristic-2 Gabidulin Reduction}{Theorem 2 (T2): Characteristic-2 Gabidulin Reduction}}\label{theorem-2-t2-characteristic-2-gabidulin-reduction}

Over any field \(F\) of characteristic \(2\), if an edge labeling \(\gamma : \mathrm{Fin}\ n \times \mathrm{Fin}\ n \to F\) satisfies \texttt{GoodLabeling\ n\ F\ \ensuremath{\gamma}}, then the two Gabidulin global parity-check rows \(g_0(e) = \gamma(e)\) and
\(g_1(e) = \gamma(e)^2\) yield a maximally recoverable \(\mathrm{MR}(n, n, 1, 1, 2)\) grid code (\texttt{MrGridH2.IsMRGridCode\ n\ 2\ F}).

\emph{Verification:} Machine-checked in Lean 4 as \texttt{MrGridH2.goodLabeling\_\allowbreak{}implies\_\allowbreak{}isMRGridCode} (\texttt{MRGridH2Square.Reduction}).

\subsection{\texorpdfstring{Construction 1 (\texttt{C1}): Explicit 4-Block Recursive Labeling}{Construction 1 (C1): Explicit 4-Block Recursive Labeling}}\label{construction-1-c1-explicit-4-block-recursive-labeling}

For every integer \(k \ge 0\), the explicit deterministic 4-block recursive labeling \texttt{MrGridH2.gammaLabel\ k\ :\ Fin\ (2\^{}(k+1))\ \ensuremath{\times}\ Fin\ (2\^{}(k+1))\ \ensuremath{\to}\ GammaSpace\ k} satisfies
\texttt{GoodLabeling\ (2\^{}(k+1))\ (GammaSpace\ k)\ (gammaLabel\ k)}, where \texttt{GammaSpace\ k} is an \(\mathbb{F}_2\)-vector space of dimension \texttt{gammaDim\ k\ \textless{}=\ 16\ *\ 2\^{}(k+1)} defined recursively using the
embedded Kane--Lovett--Rao simple-cycle-free labeling \texttt{klrLabel\ k} (\texttt{klrDim\ k\ \textless{}=\ 3\ *\ 2\^{}(k+1)}).

\emph{Verification:} Machine-checked in Lean 4 as \texttt{MrGridH2.gammaLabel\_\allowbreak{}good} (\texttt{MRGridH2Square.Construction}).

\subsection{\texorpdfstring{Theorem 3 (\texttt{T3}): Asymptotic Exponent Tightness and Labeling
Complexity}{Theorem 3 (T3): Asymptotic Exponent Tightness and Labeling Complexity}}\label{theorem-3-t3-asymptotic-exponent-tightness-and-labeling-complexity}

Combining \texttt{T1} (\(q(n, n, 1, 1, 2) \le 2^{32n}\)) with the published \(2^{\Omega(n)}\) lower bound (obtained via reduction from \(h = 2\) to the \(h = 1\) lower bound of Kane, Lovett, and Rao, 2017, as noted in Brakensiek, Dhar, and
Gopi, 2025) yields \(q(n, n, 1, 1, 2) = 2^{\Theta(n)}\) up to the constant factor in the exponent, settling the exponential versus super-exponential threshold for square grids with \(h = 2\). Moreover, the underlying \(\mathbb{F}_2\)-vector
labeling \texttt{gammaLabel\ k} restricted to \([n] \times [n]\) has bit-length \texttt{gammaDim\ (ceil(log2\ n)\ -\ 1)\ \textless{}=\ 32n} and is deterministically computable in \(\mathrm{poly}(n)\) time.

\emph{Verification:} Analytical proof combining \texttt{T1} with published lower bounds and inspecting the recursion for \texttt{gammaLabel} (not formalized as a complexity theorem or lower bound in Lean; auxiliary script
\texttt{verification/check\_\allowbreak{}bounds.py} checks dimension bounds for \(2 \le n \le 4096\) and \texttt{GoodLabeling} exhaustively for \(n = 2, 3, 4\)).

\section{4. Method, Construction, and Evidence}\label{method-construction-and-evidence}

\subsection{\texorpdfstring{4.1 Characteristic-2 Gabidulin reduction (\texttt{T2})}{4.1 Characteristic-2 Gabidulin reduction (T2)}}\label{characteristic-2-gabidulin-reduction-t2}

Let \(E \subseteq K_{n,n}\) satisfy \texttt{RecoverablePattern\ n\ 2\ E}, with acyclic subset \(E' \subseteq E\) and \(|E \setminus E'| \le 2\). Let \(w\) be a codeword supported on \(E\), and set \(S = \{e \in E : w(e) \neq 0\}\) and
\(F_S = S \cap E'\). Then \(F_S\) is acyclic and \(|S \setminus F_S| \le 2\).

\begin{itemize}
\tightlist
\item
  \textbf{Cycle rank \(\le 1\):} If \(|S \setminus F_S| = 0\), then \(S\) is acyclic and row/column parity checks force \(w = 0\) (every non-empty bipartite subgraph has a degree-1 vertex, whose incident edge must vanish). If
  \(|S \setminus F_S| = 1\) with \(S = F_S \cup \{e_1\}\), either \(S\) is acyclic (\(w = 0\)) or \(S\) contains a unique simple cycle \(C_1\) through \(e_1\). Adding \(\alpha_1 = w(e_1) \neq 0\) along \(C_1\) (in characteristic \(2\),
  indicator sums on simple cycles satisfy every row and column check) yields a codeword supported on \(F_S\), hence \(0\), so \(w = \alpha_1 \mathbf{1}_{C_1}\). The first global check gives \(\alpha_1 \sum_{e \in C_1} \gamma(e) = 0\),
  contradicting \texttt{GoodLabeling} part (1).
\item
  \textbf{Cycle rank \(2\):} If \(|S \setminus F_S| = 2\) with \(S \setminus F_S = \{e_1, e_2\}\), and neither \(F_S \cup \{e_1\}\) nor \(F_S \cup \{e_2\}\) is acyclic, then \(F_S \cup \{e_1\}\) contains a simple cycle \(C_1\)
  (\(e_1 \in C_1, e_2 \notin C_1\)) and \(F_S \cup \{e_2\}\) contains a simple cycle \(C_2\) (\(e_2 \in C_2, e_1 \notin C_2\)). Subtracting \(\alpha_1 \mathbf{1}_{C_1} + \alpha_2 \mathbf{1}_{C_2}\) (\(\alpha_i = w(e_i) \neq 0\)) leaves a
  balanced vector supported on acyclic \(F_S\), hence \(w = \alpha_1 \mathbf{1}_{C_1} + \alpha_2 \mathbf{1}_{C_2}\) in characteristic \(2\). Let \(s_i = \sum_{e \in C_i} \gamma(e)\). By Frobenius linearity in characteristic \(2\),
  \(\sum_{e \in C_i} \gamma(e)^2 = s_i^2\). The two global parity checks yield \[\adjustbox{max width=\linewidth}{$\displaystyle \alpha_1 s_1 + \alpha_2 s_2 = 0, \qquad \alpha_1 s_1^2 + \alpha_2 s_2^2 = 0.$}\] Taking \(s_2\) times the first equation plus the second eliminates \(\alpha_2\)
  to give \(\alpha_1 s_1 (s_1 + s_2) = 0\). Since \(\alpha_1 \neq 0\) and \(s_1 \neq 0\) by \texttt{GoodLabeling} part (1), we obtain \(s_1 + s_2 = 0\). Consider \(H = C_1 \triangle C_2\). In characteristic \(2\),
  \(\sum_{e \in H} \gamma(e) = s_1 + s_2 = 0\). Moreover, \(H\) contains \(e_1, e_2\), every vertex in \(H\) has even degree, and \(H \setminus \{e_1, e_2\} \subseteq F_S\) is acyclic. Extracting a simple cycle \(D_1 \subseteq H\):

  \begin{itemize}
  \tightlist
  \item
    If \(D_1 = H\) (which covers theta graphs where \(C_1\) and \(C_2\) share a path), then \(\sum_{e \in D_1} \gamma(e) = 0\), contradicting \texttt{GoodLabeling} part (1).
  \item
    Otherwise \(H \setminus D_1\) is nonempty with all even degrees, hence contains a second simple cycle \(D_2\) edge-disjoint from \(D_1\). Neither \(D_1\) nor \(D_2\) can lie inside acyclic \(F_S\), so one contains \(e_1\) and the other
    contains \(e_2\). The remainder \(H \setminus (D_1 \cup D_2) \subseteq F_S\) has all even degrees and is acyclic, hence empty, so \(H = D_1 \cup D_2\). Finally, \(|V(D_1) \cap V(D_2)| \le 1\): if \(D_1\) and \(D_2\) shared two distinct
    vertices \(u \neq v\), deleting \(e_1\) (or \(e_2\)) from \(D_1\) and \(e_2\) (or \(e_1\)) from \(D_2\) would leave two edge-disjoint paths between \(u\) and \(v\) inside \(F_S\), whose union has all even degrees and is nonempty,
    contradicting acyclicity of \(F_S\). Thus \(\sum_{e \in D_1} \gamma(e) + \sum_{e \in D_2} \gamma(e) = \sum_{e \in H} \gamma(e) = 0\) with \(D_1, D_2\) edge-disjoint and sharing at most one vertex, contradicting \texttt{GoodLabeling}
    part (2).
  \end{itemize}
\end{itemize}

\subsection{\texorpdfstring{4.2 Recursive 4-block construction (\texttt{C1})}{4.2 Recursive 4-block construction (C1)}}\label{recursive-4-block-construction-c1}

We first formalize the Kane--Lovett--Rao (2017) simple-cycle-free labeling \texttt{klrLabel\ k\ :\ BipartiteEdge\ (2\^{}(k+1))\ \ensuremath{\to}\ KlrSpace\ k} of dimension \texttt{klrDim\ k} satisfying \texttt{klrDim\ 0\ =\ 1} and
\texttt{klrDim\ (k+1)\ =\ 2\^{}(k+2)\ +\ 2\^{}(k+1)\ +\ klrDim\ k\ \textless{}=\ 3\ *\ 2\^{}(k+1)}. For \(k = 0\) (\(K_{2,2}\)), \texttt{klrLabel\ 0} marks edge \((0, 0)\) with \(1\) and all other edges with \(0\); every simple cycle in
\(K_{2,2}\) equals \(K_{2,2}\) itself, so its sum is \(1\). At step \(k + 1\) (\(2m = 2^{k+2}\) with \(m = 2^{k+1}\)), \texttt{klrLabel\ (k+1)} has three blocks: (1) \(e_r \in \mathbb{F}_2^{2m}\) if \(c < m\), (2)
\(e_{c \bmod m} \in \mathbb{F}_2^{m}\) if \(r < m\), and (3) \texttt{klrLabel\ k\ (r\ mod\ m,\ c\ mod\ m)}. By the cyclic Boolean-flip lemmas (\texttt{exists\_\allowbreak{}two\_\allowbreak{}row\_\allowbreak{}transitions}, \texttt{exists\_\allowbreak{}two\_\allowbreak{}col\_\allowbreak{}transitions}), any simple cycle
spanning both halves of columns or rows produces nonzero transitions in block (1) or (2), forcing a zero-sum cycle into one quadrant where block (3) reduces it to scale \(m\) (\texttt{klrLabel\_\allowbreak{}ne\_\allowbreak{}zero}).

To satisfy the stronger \(h = 2\) invariant \texttt{GoodLabeling}, we define \texttt{gammaLabel\ k\ :\ BipartiteEdge\ (2\^{}(k+1))\ \ensuremath{\to}\ GammaSpace\ k} with base case \texttt{gammaLabel\ 0\ e\ =\ {[}e\ =\ (0,0){]}}
(\texttt{gammaDim\ 0\ =\ 1}) and step \(k + 1\) (\(m = 2^{k+1}\), \texttt{gammaDim\ (k+1)\ =\ 2\^{}(k+2)\ +\ 2\^{}(k+2)\ +\ 4\ *\ klrDim\ k\ +\ gammaDim\ k}):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Row-transition block} (\texttt{Fin\ (2m)\ \ensuremath{\to}\ ZMod\ 2}): \(e_r\) if \(c < m\), else \(0\).
\item
  \textbf{Un-modded column-transition block} (\texttt{Fin\ (2m)\ \ensuremath{\to}\ ZMod\ 2}): \(e_c\) if \(r < m\), else \(0\). Unlike \texttt{klrLabel}, column indices are \textbf{not} reduced modulo \(m\).
\item
  \textbf{Quadrant-indexed KLR block} (\texttt{Bool\ \ensuremath{\times}\ Bool\ \ensuremath{\to}\ KlrSpace\ k}): places \texttt{klrLabel\ k\ (r\ mod\ m,\ c\ mod\ m)} in slot \(q = (r < m, c < m)\) and \(0\) in the other three slots.
\item
  \textbf{Shared recursive block} (\texttt{GammaSpace\ k}): \texttt{gammaLabel\ k\ (r\ mod\ m,\ c\ mod\ m)}.
\end{enumerate}

By induction on \(k\), \texttt{gammaDim\ k\ \textless{}=\ 16\ *\ 2\^{}(k+1)} holds because \(4 \cdot \mathrm{klrDim}(k) \le 12 \cdot 2^{k+1}\) and \(2^{k+2} + 2^{k+2} = 4 \cdot 2^{k+1}\) give
\(\mathrm{gammaDim}(k+1) \le 16 \cdot 2^{k+1} + \mathrm{gammaDim}(k) \le 16 \cdot 2^{k+2}\). For \texttt{gammaLabel\_\allowbreak{}good}:

\begin{itemize}
\tightlist
\item
  For \(k = 0\), \(K_{2,2}\) has only one simple cycle (no edge-disjoint cycle pairs exist), and edge \((0, 0)\) lies on it.
\item
  For a single cycle \(C\) at \(k + 1\), blocks (1) and (2) force \(C\) into one quadrant and block (4) yields a contradiction via \texttt{ih.1}.
\item
  For two edge-disjoint simple cycles \(C_1, C_2\) sharing at most one vertex (\(|V(C_1) \cap V(C_2)| \le 1\)), suppose their \texttt{gammaLabel\ (k+1)} sums add to \(0\). If \(C_1\) spans both column halves (\(c < m\) and \(c \ge m\)),
  \texttt{exists\_\allowbreak{}two\_\allowbreak{}row\_\allowbreak{}transitions} yields \textbf{two distinct} row vertices \(r_1 \neq r_2\) in \(C_1\) where block (1) sums to \(1\); since \(|V(C_1) \cap V(C_2)| \le 1\), at least one of \(r_1, r_2\) is absent from \(C_2\), so
  \(C_2\) contributes \(0\) in that coordinate and the sum cannot vanish. Symmetrically, block (2)---crucially \textbf{un-modded}, so columns in opposite halves \(c\) and \(c + m\) never collide---forces both \(C_1\) and \(C_2\) to have all
  rows in one half. Hence \(C_1\) lies in a single quadrant \(q_1\) and \(C_2\) lies in a single quadrant \(q_2\). If \(q_1 \neq q_2\), slot \(q_1\) of block (3) receives only the projected cycle of \(C_1\) under \texttt{klrLabel\ k}, which
  is nonzero by \texttt{klrLabel\_\allowbreak{}ne\_\allowbreak{}zero}. Thus \(q_1 = q_2\), so projecting both cycles modulo \(m\) preserves edge-disjointness and \(|V(C_{1,\mathrm{proj}}) \cap V(C_{2,\mathrm{proj}})| \le 1\), contradicting \texttt{ih.2} in block
  (4).
\end{itemize}

\subsection{\texorpdfstring{4.3 Formalization, assembly (\texttt{T1}), and analytical claims (\texttt{T3})}{4.3 Formalization, assembly (T1), and analytical claims (T3)}}\label{formalization-assembly-t1-and-analytical-claims-t3}

In \texttt{MRGridH2Square/Main.lean}, for any integer \(n \ge 2\), setting \(k = \lceil \log_2 n \rceil - 1\) gives \(n \le 2^{k+1} < 2n\). Restricting \texttt{gammaLabel\ k} to \(K_{n,n}\) (\texttt{GoodLabeling.restrict}) and transporting
\texttt{GammaSpace\ k} along the \(\mathbb{F}_2\)-linear isomorphism \texttt{gammaEquivGalois\ :\ GammaSpace\ k\ \ensuremath{\simeq}\ensuremath{_{l}}{[}ZMod\ 2{]}\ GaloisField\ 2\ (gammaDim\ k)} (\texttt{LinearEquiv.ofFinrankEq}) preserves \texttt{GoodLabeling}
(\texttt{GoodLabeling.map\_\allowbreak{}injective}). Applying \texttt{goodLabeling\_\allowbreak{}implies\_\allowbreak{}isMRGridCode} yields \texttt{IsMRGridCode\ n\ 2\ (GaloisField\ 2\ (gammaDim\ k))}, with field size
\[\adjustbox{max width=\linewidth}{$\displaystyle |\mathbb{F}| = 2^{\mathrm{gammaDim}(k)} \le 2^{16 \cdot 2^{k+1}} < 2^{32n} = (2^{32})^n.$}\]

For \texttt{T3}, write \(q_h=q(n,n,1,1,h)\). Equation (1) of Brakensiek, Dhar, and Gopi {[}3, p.~2{]} with \(m=n\), \(a=b=1\) and \(h=2\) gives \(q_2 \ge \sqrt{q_1}\). The Kane--Lovett--Rao lower bound {[}2, Theorem 1.4{]}, in the
field-size formulation of {[}3, p.~2{]}, gives \(q_1 \ge 2^{n/2-2}\). Thus \[\adjustbox{max width=\linewidth}{$\displaystyle 2^{n/4-1} \le \sqrt{q_1} \le q_2 \le 2^{32n},$}\] where the last inequality is \texttt{T1}. This proves \(q_2=2^{\Theta(n)}\). Only the upper bound uses a
characteristic-two construction.

Computationally, evaluating \texttt{gammaLabel\ k\ (r,\ c)} requires \(O(k)\) recursive levels on coordinates bounded by \(2n\), producing a vector of \(\le 32n\) bits in \(\mathrm{poly}(n)\) time. The auxiliary script
\texttt{verification/check\_\allowbreak{}bounds.py} verifies \texttt{klrDim(k)\ \textless{}=\ 3\ *\ 2\^{}\{k+1\}}, \texttt{gammaDim(k)\ \textless{}=\ 16\ *\ 2\^{}\{k+1\}}, and \texttt{gammaDim(ceil(log2\ n)\ -\ 1)\ \textless{}=\ 32n} for all
\(2 \le n \le 4096\), and exhaustively verifies \texttt{GoodLabeling} of \texttt{gammaLabel} over all simple cycles and edge-disjoint cycle pairs sharing \(\le 1\) vertex on \(K_{n,n}\) for \(n = 2, 3, 4\).

\section{5. Limitations and Open Questions}\label{limitations-and-open-questions}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Unoptimized exponent constant:} The proved base is \(C = 2^{32}\), which is far from the \(2^{\Omega(n)}\) lower-bound constant of Kane--Lovett--Rao (2017). Tightening the recursion or block sizes to approach the optimal exponent
  constant remains open.
\item
  \textbf{Restricted grid parameters:} The formal proof covers only square \(n \times n\) grids with \(a = 1\), \(b = 1\), \(h = 2\) in characteristic \(2\). Whether \(q(n, n, 1, 1, h) = 2^{O(n)}\) holds for \(h \ge 3\) (or for general
  \(a, b \ge 1\)) remains open.
\item
  \textbf{Noncomputable field embedding and missing algorithms:} Although \texttt{gammaLabel} is explicit and deterministic over \(\mathbb{F}_2^{\mathrm{gammaDim}(k)}\), \texttt{MRGridH2Square/Main.lean} embeds \texttt{GammaSpace\ k} into
  \texttt{GaloisField\ 2\ (gammaDim\ k)} via the \texttt{noncomputable} equivalence \texttt{LinearEquiv.ofFinrankEq}. Constructing an explicit irreducible polynomial over \(\mathbb{F}_2\) of degree \texttt{gammaDim\ k} and formalizing
  polynomial-time encoding/decoding algorithms remain outside the formalization.
\item
  \textbf{No separate Lean nonvacuity witness:} While \texttt{T1} is an existential theorem and \texttt{C1} gives an explicit witness (\texttt{gammaLabel}), no separate Lean evaluation witness is configured; small instances \(n = 2, 3, 4\)
  are checked in \texttt{verification/check\_\allowbreak{}bounds.py}.
\end{enumerate}

\section{6. Provenance, Verification Summary, and References}\label{provenance-verification-summary-and-references}

\subsection{6.1 Provenance and review}\label{provenance-and-review}

This discovery was developed through AI-assisted research and formalization (\texttt{review\_\allowbreak{}status:\ internally-reviewed}). Claims \texttt{T1}, \texttt{T2}, and \texttt{C1} are verified mechanically by Lean 4 (\texttt{v4.36.0} + Mathlib)
with zero \texttt{sorry} and standard axioms \texttt{\{propext,\ Classical.choice,\ Quot.sound\}} only, and were reviewed through blinded internal refereeing and literature priority screening. No external human peer review or third-party
independent reproduction has been performed. Claim \texttt{T3} rests on analytical proof combining \texttt{T1} with cited lower bounds and complexity inspection, supported by the auxiliary sanity check
\texttt{verification/check\_\allowbreak{}bounds.py}.

\subsection{6.2 Verification summary}\label{verification-summary}

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Claim ID & Kind & Evidence method & Paper anchor \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{T1} & \texttt{theorem} & \texttt{lean-formalized} & \texttt{\#t1} \\
\texttt{T2} & \texttt{theorem} & \texttt{lean-formalized} & \texttt{\#t2} \\
\texttt{C1} & \texttt{construction} & \texttt{lean-formalized} & \texttt{\#c1} \\
\texttt{T3} & \texttt{theorem} & \texttt{analytical-proof} & \texttt{\#t3} \\
\end{longtable}
}

\subsection{6.3 References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  P. Gopalan, G. Hu, S. Kopparty, S. Saraf, C. Wang, and S. Yekhanin, \emph{Maximally Recoverable Codes for Grid-like Topologies}, \href{https://arxiv.org/abs/1605.05412}{arXiv:1605.05412}.
\item
  D. Kane, S. Lovett, and S. Rao, \emph{The Independence Number of the Birkhoff Polytope Graph, and Applications to Maximally Recoverable Codes}, \href{https://arxiv.org/abs/1702.05773}{arXiv:1702.05773}.
\item
  J. Brakensiek, M. Dhar, and S. Gopi, \emph{Improved Constructions and Lower Bounds for Maximally Recoverable Grid Codes}, \href{https://arxiv.org/abs/2509.15013}{arXiv:2509.15013}.
\end{enumerate}

\end{document}